\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The spectral radius of graph powers: two conjectures of Fan and Wang}, pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{conjecture}[theorem]{Conjecture}

\newcommand{\T}{^{\mathsf T}}
\newcommand{\file}[1]{\texttt{#1}}

\title[The spectral radius of graph powers]{The spectral radius of graph powers: two conjectures of Fan and Wang}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
The $k$-th power $G^k$ of a connected graph $G$ joins two vertices if their distance in $G$ is at most $k$. Let
$\rho(G^k)$ be its spectral radius. In 2014 Fan and Wang stated two conjectures on squares. The first one says that
$\rho(U_n^2)<\rho(C_n^2)$ for $n\ge5$, where $C_n$ is the cycle with $n$ vertices and $U_n$ is a triangle with a path
attached to it, also with $n$ vertices. The second one says that among all trees with $n$ vertices and diameter $d$ the
square has the largest spectral radius if the tree is a path with all other vertices attached to its middle vertex. We
prove both conjectures and extend them to all powers $k\ge2$. The proof of the first one is a table with five rows. It
follows that $U_n$ is the only unicyclic graph with $n\ge k+3$ vertices and the smallest $\rho(G^k)$. In the second one
the tree is the only extremal tree if $d\ge2k-2$, so in particular for squares. That it has the largest value for $k=2$
can also be deduced from a theorem of Fan and Wang and a recent lemma of Sangeetha C and Das. The uniqueness and the case
$k\ge3$ are new and answer a part of a question of the latter authors.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The conjectures}

All graphs in this paper are finite, simple and connected. For a graph $G$ and an integer $k\ge1$ the \emph{$k$-th
power} $G^k$ has the same vertices as $G$, and two different vertices are adjacent in $G^k$ if their distance in $G$ is at
most $k$. The graph $G^2$ is called the \emph{square} of $G$. The \emph{spectral radius} $\rho(G)$ is the largest
eigenvalue of the adjacency matrix of $G$.

Let $P_n$ and $C_n$ be the path and the cycle with $n$ vertices. For $n\ge4$ let $U_n$ be the graph with $n$ vertices that
consists of a triangle and a path with one end at a vertex of the triangle. For $2\le i\le d\le n-2$ let $T_{n,d}(i)$ be
the tree that consists of a path $v_1v_2\cdots v_{d+1}$ and of $n-d-1$ further vertices, which are all joined to $v_i$. It
has $n$ vertices and the diameter $d$. Let
\[
  B_{n,d}=T_{n,d}\bigl(\lfloor d/2\rfloor+1\bigr) .
\]
Here the further vertices are attached to a middle vertex of the path, see Figure~\ref{fig}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[v/.style={circle,draw,inner sep=1.4pt,font=\footnotesize},b/.style={circle,fill,inner sep=1.4pt}]
  \node[v,label={left:$u$}] (u) at (0,0.6) {3};
  \node[v,label={left:$w$}] (w) at (0,-0.6) {3};
  \node[v,label={above:$v_1$}] (a1) at (1,0) {4};
  \node[v,label={above:$v_2$}] (a2) at (2,0) {5};
  \node[v,label={above:$v_3$}] (a3) at (3,0) {5};
  \node[v,label={above:$v_4$}] (a4) at (4,0) {5};
  \node[v,label={above:$v_5$}] (a5) at (5,0) {5};
  \node[v,label={above:$v_6$}] (a6) at (6,0) {5};
  \draw (u)--(w);
  \draw (u)--(a1);
  \draw (w)--(a1);
  \draw (a1)--(a2)--(a3)--(a4)--(a5)--(a6);
  \begin{scope}[xshift=7.6cm]
  \foreach \i in {1,...,7} \node[b,label={below:$v_\i$}] (c\i) at (0.9*\i-0.9,0) {};
  \foreach \i in {1,...,4} \node[b] (e\i) at (1.65+0.42*\i,0.9) {};
  \draw (c1)--(c2)--(c3)--(c4)--(c5)--(c6)--(c7);
  \foreach \i in {1,...,4} \draw (c4)--(e\i);
  \end{scope}
\end{tikzpicture}
\caption{The graph $U_8$ with the numbers that prove Conjecture~\ref{conj1}, and the tree $B_{11,6}=T_{11,6}(4)$.}
\label{fig}
\end{figure}

Fan and Wang \cite{FW} studied the spectral radius of squares. Among all graphs with $n\ge4$ vertices the path has the
smallest $\rho(G^2)$ \cite[Corollary 3.6]{FW}. Among all \emph{unicyclic} graphs with $n\ge5$ vertices, that is, graphs
with as many edges as vertices, only $U_n$ or $C_n$ can have the smallest $\rho(G^2)$ \cite[Theorem 4.4]{FW}. Among all
trees with $n$ vertices and diameter $d$ only the trees $T_{n,d}(i)$ can have the largest $\rho(T^2)$
\cite[Theorem 5.2]{FW}. (In the statement of this theorem the word \emph{minimizing} has to be read as
\emph{maximizing}.) In the last two cases the final answer was left as a conjecture.

\begin{conjecture}[Fan and Wang {\cite[Conjecture 1]{FW}}]\label{conj1}
$\rho(U_n^2)<\rho(C_n^2)$ for all $n\ge5$.
\end{conjecture}

\begin{conjecture}[Fan and Wang {\cite[Conjecture 2]{FW}}]\label{conj2}
Among all trees with $n$ vertices and diameter $d$ the tree $B_{n,d}$ has the largest $\rho(T^2)$.
\end{conjecture}

Fan and Wang checked the first conjecture for $n\le100$ by computer. For the graphs themselves the order is the other way
round, because $\rho(C_n)=2<\rho(U_n)$. So the conjecture says that for unicyclic graphs the smallest spectral radius and
the smallest spectral radius of the square belong to different graphs.

\subsection{Results}

We prove both conjectures and extend them to all powers.

\begin{theorem}\label{thm:cycle}
Let $k\ge2$ and $n\ge k+3$. Then $\rho(U_n^k)<\rho(C_n^k)$.
\end{theorem}

For $n\le k+2$ both powers are complete graphs. The case $k=2$ is Conjecture~\ref{conj1}. Its proof is Table~\ref{tab} in
Section~\ref{sec:cycle}.

\begin{corollary}\label{cor}
Let $k\ge2$ and $n\ge k+3$. Among all unicyclic graphs $G$ with $n$ vertices the graph $U_n$ is the only one with the
smallest $\rho(G^k)$.
\end{corollary}

\begin{theorem}\label{thm:trees}
Let $k\ge2$ and $2\le d\le n-2$. Every tree $T$ with $n$ vertices and diameter $d$ satisfies
\[
  \rho(T^k)\le\rho(B_{n,d}^k) .
\]
If $d\ge2k-2$, then equality holds only if $T$ is isomorphic to $B_{n,d}$.
\end{theorem}

For $k=2$ the condition $d\ge2k-2$ is always satisfied. So Conjecture~\ref{conj2} is true, and the extremal tree is
unique. For $k\ge3$ the condition cannot be dropped: if $3\le d\le2k-3$ and $n\ge d+3$, then there is another tree with the
same $k$-th power as $B_{n,d}$. We show this at the end of Section~\ref{sec:trees}.

\subsection{What was known and what is new}

We know of no earlier proof of Conjecture~\ref{conj1}. For Conjecture~\ref{conj2} this is different. Recently Sangeetha C
and Das \cite{SD} proved that for every $k$ the path has the smallest $\rho(G^k)$ among all graphs with $n$ vertices. Their
Lemma 3.1 is about a tree with two pendant paths at the same vertex. If the end vertex of the shorter one is moved to the
end of the longer one, then $\rho(T^k)$ does not increase. The same holds for two paths of the same length. For the trees
$T_{n,d}(i)$ this means that
\begin{equation}\label{eq:SD}
  \rho\bigl(T_{n,d}(i)^k\bigr)\le\rho\bigl(T_{n,d}(i+1)^k\bigr)\qquad\text{for }2\le i\le\tfrac d2 .
\end{equation}
For $k=2$, this and \cite[Theorem 5.2]{FW} together show that $B_{n,d}$ has the largest value in Conjecture~\ref{conj2}.
This consequence is not stated in \cite{SD}, and \cite{FW} is not mentioned there. New in Theorem~\ref{thm:trees} are the
uniqueness, for every $k$, and the reduction to the trees $T_{n,d}(i)$ for $k\ge3$. For the uniqueness we have to know when
\eqref{eq:SD} is a strict inequality. We use another method for this, which also gives a new proof of \eqref{eq:SD}.
Corollary~\ref{cor} for $k\ge3$ is also new. There we use Lemma 3.1 of \cite{SD}.

Question 5.3 in \cite{SD} asks for the extremal trees with given maximum degree, diameter or matching number, for
$\rho(T^k)$ and for the largest eigenvalue of the distance matrix of $T^k$. Theorem~\ref{thm:trees} answers the part about
the largest $\rho(T^k)$ for given diameter. The trees with given diameter and the largest $\rho(T)$, which is the case
$k=1$, were determined by Guo and Shao \cite{GS}. Chen, Li, Wang and Meng \cite{CLWM} studied squares with the matrices
$\alpha\Delta+(1-\alpha)A$ in place of the adjacency matrix $A$, where $\Delta$ is the diagonal matrix of the degrees.
According to the abstract, their paper has bounds for all graphs and finds the three largest values for trees. The full
text was not accessible to us.

\section{The cycle and the triangle with a path}\label{sec:cycle}

We use two standard facts.

\begin{lemma}\label{lem:standard}
Let $H$ be a connected graph with the adjacency matrix $A$.
\begin{enumerate}
\item[(a)] If $H'$ is a subgraph of $H$ and $H'\ne H$, then $\rho(H')<\rho(H)$.
\item[(b)] Let $r$ be a real number and $y$ a vector with positive entries such that every entry of $Ay$ is at most the
corresponding entry of $ry$, and at least one entry is smaller. Then $\rho(H)<r$.
\end{enumerate}
\end{lemma}

\begin{proof}
For (a) see \cite[Lemma 2.2]{FW}. For (b) let $x$ be an eigenvector of $A$ for $\rho(H)$ with positive entries. Then
$\rho(H)\,x\T y=x\T Ay<r\,x\T y$, and $x\T y>0$.
\end{proof}

Let $u$ and $w$ be the two vertices of the triangle in $U_n$ that do not lie on the path, and let $v_1,v_2,\dots,v_{n-2}$
be the vertices of the path, where $v_1$ lies in the triangle. The distance of $u$ and $w$ is $1$, the distance of $u$ or
$w$ and $v_i$ is $i$, and the distance of $v_i$ and $v_j$ is $|i-j|$.

\begin{table}[ht]
\centering
\begin{tabular}{lclcc}
\toprule
vertex & number & neighbors in $U_n^2$ & sum at the neighbors & $4\times$ number\\
\midrule
$u$ (and $w$) & $3$ & $w,\,v_1,\,v_2$ & $3+4+5=12$ & $12$\\
$v_1$ & $4$ & $u,\,w,\,v_2,\,v_3$ & $3+3+5+5=16$ & $16$\\
$v_2$ & $5$ & $u,\,w,\,v_1,\,v_3,\,v_4$ & $3+3+4+5+5=20$ & $20$\\
$v_3$ & $5$ & $v_1,\,v_2,\,v_4,\,v_5$ & $4+5+5+5=19$ & $20$\\
$v_i$, $i\ge4$ & $5$ & $v_{i-2},\,v_{i-1},\,v_{i+1},\,v_{i+2}$ & $5+5+5+5=20$ & $20$\\
\bottomrule
\end{tabular}
\caption{The proof of Conjecture~\ref{conj1}. If a neighbor does not exist, because the path is too short, the sum is
smaller.}
\label{tab}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:cycle} for $k=2$]
We give the number $3$ to $u$ and $w$, the number $4$ to $v_1$ and the number $5$ to all other vertices.
Table~\ref{tab} shows that for every vertex the sum of the numbers at its neighbors in $U_n^2$ is at most four times its
own number. For the last vertex of the path the sum is smaller. So $\rho(U_n^2)<4$ by Lemma~\ref{lem:standard}(b). For
$n\ge5$ every vertex of $C_n^2$ has four neighbors, and $\rho(C_n^2)=4$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cycle} for all $k\ge2$]
Let $a=k^2-1$ and $c=(k-1)(2k+1)=2k^2-k-1$. We give the number $a$ to $u$ and $w$, the number $c-1$ to
$v_1,\dots,v_{k-1}$, and the number $c$ to all other vertices of the path. For $k=2$ these are the numbers $3$, $4$, $5$
from above. For every vertex let $\Sigma$ be the sum of the numbers at its neighbors in $U_n^k$. We show that $\Sigma$ is
at most $2k$ times the number at the vertex itself. Note that the path has $n-2\ge k+1$ vertices.

\emph{The vertices $u$ and $w$.} The neighbors of $u$ are $w$ and $v_1,\dots,v_k$. So
\[
  \Sigma=a+(k-1)(c-1)+c=a+kc-(k-1)=a+(k-1)(2k^2+k-1)=a+(2k-1)(k-1)(k+1)=2ka .
\]
The same holds for $w$.

\emph{The vertices $v_i$ with $1\le i\le k-1$.} The neighbors are $u$, $w$, the other $k-2$ of the vertices
$v_1,\dots,v_{k-1}$, and those of the vertices $v_k,\dots,v_{k+i}$ that exist. These are at most $i+1\le k$. So
\[
  \Sigma\le2a+(k-2)(c-1)+kc=2k(c-1)-(2k+1)(k-2)\le2k(c-1) .
\]

\emph{The vertex $v_k$.} The neighbors are $u$, $w$, $v_1,\dots,v_{k-1}$ and at most $k$ vertices with the number $c$. So
$\Sigma\le2a+(k-1)(c-1)+kc=2kc$, because $2a-(k-1)=c$.

\emph{The vertices $v_i$ with $i\ge k+1$.} They are not adjacent to $u$ and $w$ and have at most $2k$ neighbors. So
$\Sigma\le2kc$. The last vertex $v_{n-2}$ has only $k$ neighbors, and there $\Sigma\le kc<2kc$.

By Lemma~\ref{lem:standard}(b) we have $\rho(U_n^k)<2k$. If $n\ge2k+1$, then every vertex of $C_n^k$ has $2k$ neighbors, so
$\rho(C_n^k)=2k$, and the theorem is proved. If $k+3\le n\le2k$, then $C_n^k$ is a complete graph, because no distance in
$C_n$ is larger than $n/2$. But $U_n^k$ is not complete, because the distance of $u$ and $v_{n-2}$ is $n-2>k$. So the
theorem follows from Lemma~\ref{lem:standard}(a).
\end{proof}

\section{Trees with given diameter}\label{sec:trees}

In this section we prove Theorem~\ref{thm:trees}. Let $k\ge2$ and $2\le d\le n-2$ be fixed. We write $T(i)$ for
$T_{n,d}(i)$ and put $m=n-d-1\ge1$. For a path $v_1\cdots v_{d+1}$, an index $j$ and an integer $l$ let $W_l(j)$ be the set
of all vertices $v_h$ of the path with $|h-j|\le l$. It is empty for $l<0$.

\subsection{Reduction to the trees \texorpdfstring{$T(i)$}{T(i)}}

\begin{lemma}\label{lem:reduction}
Let $T$ be a tree with $n$ vertices and diameter $d$. Then there is an $i\in\{2,\dots,d\}$ with
$\rho(T^k)\le\rho(T(i)^k)$. If $d\ge2k-2$ and $T$ is not isomorphic to any of the trees $T(2),\dots,T(d)$, then there is
such an $i$ with $\rho(T^k)<\rho(T(i)^k)$.
\end{lemma}

\begin{proof}
Let $v_1\cdots v_{d+1}$ be a longest path in $T$, and let $x$ be the eigenvector of the adjacency matrix $A(T^k)$ for
$\rho(T^k)$ that has positive entries and length $1$. For a set $W$ of vertices we write $x(W)$ for the sum of the entries
of $x$ in $W$. We choose $i\in\{2,\dots,d\}$ such that $x(W_{k-1}(i))$ is as large as possible. The $m$ vertices of $T$
that do not lie on the path are called the \emph{outer} vertices.

Let $z$ be an outer vertex, let $v_j$ be the vertex of the path that is closest to $z$, and let $h\ge1$ be the distance of
$z$ and $v_j$. Then the distance of $z$ and $v_l$ is $h+|l-j|$ for every $l$, and $2\le j\le d$, because otherwise there
would be a longer path. So the neighbors of $z$ in $T^k$ that lie on the path form the set $W_{k-h}(j)$, and
\begin{equation}\label{eq:windows}
  x(W_{k-h}(j))\le x(W_{k-1}(j))\le x(W_{k-1}(i)) .
\end{equation}

We use the path and the outer vertices of $T$ also as the vertices of $T(i)$, where all outer vertices are joined to $v_i$.
In $T(i)^k$ every outer vertex is adjacent to the vertices in $W_{k-1}(i)$ and to all other outer vertices, because these
have the distance $2\le k$. Between vertices of the path both powers have the same edges. Hence
$x\T A(T(i)^k)x-x\T A(T^k)x$ is the sum of the numbers $2x_z\bigl(x(W_{k-1}(i))-x(W_{k-h}(j))\bigr)$ over all outer
vertices $z$, with $h$ and $j$ as above, and of the numbers $2x_zx_{z'}$ over all pairs of outer vertices $z,z'$ that are
not adjacent in $T^k$. By \eqref{eq:windows} all these numbers are nonnegative. So
\begin{equation}\label{eq:Rayleigh}
  \rho(T(i)^k)\ge x\T A(T(i)^k)x\ge x\T A(T^k)x=\rho(T^k) .
\end{equation}

Now let $d\ge2k-2$, and suppose that $\rho(T(i)^k)=\rho(T^k)$. We show that $T$ is isomorphic to $T(i)$. Equality in
\eqref{eq:Rayleigh} implies equality in \eqref{eq:windows} for every outer vertex $z$. Since the entries of $x$ are
positive, this gives $W_{k-h}(j)=W_{k-1}(j)$. If $h\ge2$, then this is only possible if $W_{k-h}(j)$ is the whole path.
Then $j-1\le k-h$ and $d+1-j\le k-h$, so $d\le2(k-h)\le2k-4$, a contradiction. So $h=1$, and every outer vertex is joined
to a vertex $v_j$ of the path.

By \eqref{eq:Rayleigh} the quadratic form of $A(T(i)^k)$ has its maximum on the unit sphere at $x$. So $x$ is also an
eigenvector of $A(T(i)^k)$, for the same eigenvalue, and $A(T(i)^k)x=A(T^k)x$. For a vertex $v_l$ of the path this equation
says that the entries of $x$ at the outer vertices that are adjacent to $v_l$ have the same sum in both powers. In
$T(i)^k$ these are all outer vertices if $v_l\in W_{k-1}(i)$, and there are none otherwise. As the entries are positive, the
same must be true in $T^k$. Hence $W_{k-1}(j)=W_{k-1}(i)$ for every $v_j$ that is joined to an outer vertex.

Suppose that $j<i$ for one of them. If $v_1$ did not lie in $W_{k-1}(i)$, then the first vertex of $W_{k-1}(i)$ would be
$v_{i-k+1}$, and $W_{k-1}(j)$ would contain a vertex before it. So $v_1\in W_{k-1}(i)$, that is, $i-1\le k-1$. In the same
way $v_{d+1}\in W_{k-1}(j)$, that is, $d+1-j\le k-1$. The sum of these inequalities is $d+i-j\le2k-2$, and so
$d\le2k-3$, a contradiction. The case $j>i$ is symmetric. So all outer vertices are joined to $v_i$.
\end{proof}

\subsection{An equation for the spectral radius}

Let $A$ be the adjacency matrix of the $k$-th power of the path $v_1\cdots v_{d+1}$, and let $\rho_0$ be its largest
eigenvalue. For a number $r$ we write $r-A$ for the matrix $rI-A$. If $r>\rho_0$, then $r-A$ is positive definite, and the
entries of the inverse matrix $(r-A)^{-1}=\sum_{t\ge0}A^t/r^{t+1}$ are nonnegative. For $2\le i\le d$ let $u_i$ be the
vector on the path that is $1$ on $W_{k-1}(i)$ and $0$ elsewhere, and let
\[
  g_i(r)=u_i\T(r-A)^{-1}u_i\qquad(r>\rho_0) .
\]

\begin{lemma}\label{lem:equation}
Let $r_i=\rho(T(i)^k)$. Then $r_i>\rho_0$ and $r_i-m+1=m\,g_i(r_i)$. If $g_j(r_i)\ge g_i(r_i)$, then $r_j\ge r_i$, and if
$g_j(r_i)>g_i(r_i)$, then $r_j>r_i$.
\end{lemma}

\begin{proof}
The $k$-th power of the path is a proper subgraph of $T(i)^k$, so $r_i>\rho_0$ by Lemma~\ref{lem:standard}(a). Take the
eigenvector of $T(i)^k$ for $r=r_i$ with positive entries. It is unique up to a factor, and the $m$ outer vertices can be
permuted, so it has the same entry $s$ at all of them. Let $y$ be its part on the path. The equations for the eigenvector
are
\[
  rs=(m-1)s+u_i\T y,\qquad ry=Ay+ms\,u_i .
\]
The second one gives $y=ms\,(r-A)^{-1}u_i$. We insert this in the first one, divide by $s$ and get $r-m+1=m\,g_i(r)$.

The function $h_j(r)=m\,g_j(r)-(r-m+1)$ is strictly decreasing for $r>\rho_0$, because the derivative of $g_j$ is
$-|(r-A)^{-1}u_j|^2$. We have $h_j(r_j)=0$ and $h_i(r_i)=0$. If $g_j(r_i)\ge g_i(r_i)$, then
$h_j(r_i)\ge h_i(r_i)=0=h_j(r_j)$, and so $r_i\le r_j$. With strict inequalities we get $r_i<r_j$.
\end{proof}

\subsection{Two neighboring trees}

\begin{lemma}\label{lem:compare}
Let $2\le i\le d/2$ and $r>\rho_0$. If $i\le d+1-k$, then $g_i(r)<g_{i+1}(r)$. If $i\ge d+2-k$, then
$g_i(r)=g_{i+1}(r)$.
\end{lemma}

\begin{proof}
Let $p=i-1$ and $q=d+1-i$ be the numbers of vertices of the path before and after $v_i$. Then $p+q=d$ and
$q-p=d+2-2i\ge2$. If $i\ge d+2-k$, then $p<p+1<q\le k-1$, so $W_{k-1}(i)$ and $W_{k-1}(i+1)$ are both the whole path.
Hence $u_i=u_{i+1}$ and $g_i=g_{i+1}$. From now on let $i\le d+1-k$, that is, $q\ge k$.

\emph{Two extensions of one path.} We use integers as names for the vertices of paths. If $v_i$ gets the name $0$, then the
path becomes the interval $\{-p,\dots,q\}$, and $u_i$ is $1$ at the integers $b$ with $|b|\le k-1$ and $0$ elsewhere. If
$v_{i+1}$ gets the name $0$, then the path becomes $\{-p-1,\dots,q-1\}$, and $u_{i+1}$ is described in the same way. Both
intervals arise from
\[
  I=\{-p,\dots,q-1\},
\]
which has $d$ elements, if one element is added, namely $q$ or $-p-1$. Let $A_I$ be the adjacency matrix of the $k$-th
power of the path on $I$. It is a principal submatrix of $A$, so its eigenvalues are at most $\rho_0<r$. For $b\in I$ let
$u(b)=1$ if $|b|\le k-1$ and $u(b)=0$ otherwise. The vector $f=(r-A_I)^{-1}u$ has nonnegative entries.

Let $z$ be one of the two new elements, let $e=1$ if $|z|\le k-1$ and $e=0$ otherwise, let $\sigma$ be the vector on $I$
that is $1$ at the neighbors of $z$ and $0$ elsewhere, and let $\delta=r-\sigma\T(r-A_I)^{-1}\sigma$. We solve the linear
equations
\[
  (r-A_I)y-\eta\sigma=u,\qquad r\eta-\sigma\T y=e
\]
for the vector $y$ on $I$ and the number $\eta$ at $z$. The first one gives $y=f+\eta(r-A_I)^{-1}\sigma$, and then the
second one gives $\eta\delta=e+\sigma\T f$. So
\begin{equation}\label{eq:block}
  u\T y+e\eta=u\T f+\eta\,(\sigma\T f+e)=u\T f+\frac{(e+\sigma\T f)^2}\delta .
\end{equation}
Here $\delta>0$, because $1/\delta$ is a diagonal entry of the inverse of a positive definite matrix. For $z=q$ the left
side is $g_i(r)$, and for $z=-p-1$ it is $g_{i+1}(r)$.

\emph{The reflection.} The map $b\mapsto b'=q-1-p-b$ is a reflection of $I$. It is an automorphism of the $k$-th power of
the path on $I$, and it exchanges the neighbors of $q$ in $I$ with the neighbors of $-p-1$ in $I$. So $\delta$ is the same
number for both choices of $z$. Let $S$ be the set of the neighbors of $-p-1$ in $I$. It consists of the first $\min(k,d)$
elements of $I$. Let $D(b)=f(b)-f(b')$ for $b\in I$. Since $q\ge k$, we have $e=0$ for $z=q$. Let $\varepsilon$ be the value
of $e$ for $z=-p-1$, so $\varepsilon=1$ if $p+1\le k-1$ and $\varepsilon=0$ otherwise. The numbers $e+\sigma\T f$ are
nonnegative, so by \eqref{eq:block} we have to show that
\begin{equation}\label{eq:goal}
  \varepsilon+\sum_{b\in S}D(b)>0 .
\end{equation}

\emph{The left half.} Let $c=(q-1-p)/2$ be the center of the reflection. It is positive. Let $L$ be the set of all $b\in I$
with $b<c$. We show that
\begin{equation}\label{eq:D}
  D(b)\ge0\qquad\text{for all }b\in L .
\end{equation}
This implies that the sum in \eqref{eq:goal} is nonnegative. For if $b$ and $b'$ both lie in $S$, then $D(b)+D(b')=0$, and
$D(c)=0$ if $c\in I$. What remains is a sum over elements of $L$, because $S$ contains with every element all smaller ones.

For the proof of \eqref{eq:D} let $u'(b)=u(b')$. The equation $(r-A_I)f=u$ and its reflection show that
$(r-A_I)D=u-u'$. We write this equation for $b\in L$ and combine the terms with $D(l)$ and $D(l')=-D(l)$ for $l\in L$. This
gives
\begin{equation}\label{eq:half}
  rD(b)-\sum_{l\in L}B(b,l)D(l)=u(b)-u(b')\qquad(b\in L),
\end{equation}
where $B(b,l)=A_I(b,l)-A_I(b,l')$. We need three properties.

(i) \emph{For $b\ne l$ the entry $B(b,l)$ is $0$ or $1$, and $B(b,b)$ is $0$ or $-1$.} The second part is clear. We have
$l'-b=(c-l)+(c-b)>|l-b|$. So if $b$ and $l'$ are adjacent, then $l'-b\le k$ and $|l-b|<k$, and for $b\ne l$ the elements $b$
and $l$ are adjacent as well.

(ii) \emph{All eigenvalues of $B$ are smaller than $r$.} If $By=\beta y$, then we extend $y$ to $I$ by $y(l')=-y(l)$, and by
$y(c)=0$ if $c\in I$. The result is an eigenvector of $A_I$ for the eigenvalue $\beta$. So $\beta\le\rho_0<r$.

(iii) \emph{$u(b)\ge u(b')$ for all $b\in L$.} We have $b'=2c-b$ and $0<c<b'$. So $b<b'$ and $-b<b'$, that is, $|b|<b'$.
Hence $u(b')=1$ implies $u(b)=1$.

By (i) the matrix $B+1$, where $1$ stands for the identity matrix, is symmetric and has nonnegative entries. So no
eigenvalue of $B+1$ has a larger absolute value than the largest eigenvalue, which is smaller than $r+1$ by (ii). Therefore
\begin{equation}\label{eq:series}
  (r-B)^{-1}=\bigl((r+1)-(B+1)\bigr)^{-1}=\sum_{t\ge0}\frac{(B+1)^t}{(r+1)^{t+1}}
\end{equation}
has nonnegative entries. Now \eqref{eq:D} follows from \eqref{eq:half} and (iii).

\emph{The strict inequality.} If $p+1\le k-1$, then $\varepsilon=1$, and \eqref{eq:goal} holds. Let $p\ge k-1$. Then
$q\ge p+2\ge k+1$, so $d\ge2k$ and $S=\{-p,\dots,-p+k-1\}$. This set does not contain the last element $(-p)'=q-1$ of $I$.
So $D(-p)$ is not cancelled in \eqref{eq:goal}, and it is enough to show that $D(-p)>0$.

Let $b_0=-(k-1)$. It lies in $L$, because $-p\le b_0<0$. We have $u(b_0)=1$, and $u(b_0')=0$ because $b_0'=2c+k-1>k-1$. For
$-p\le b<b_0$ the elements $b$ and $b+1$ are adjacent, while the distance of $b$ and $(b+1)'$ is
$2c-1-2b\ge2c-1+2k>k$. So $B(b,b+1)=1$. Hence the entry of $(B+1)^t$ in the row $-p$ and the column $b_0$ is positive for
$t=b_0+p$. By \eqref{eq:series} the corresponding entry of $(r-B)^{-1}$ is positive, and \eqref{eq:half} with (iii) gives
$D(-p)>0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:trees}}

The trees $T(i)$ and $T(d+2-i)$ are isomorphic, since the path can be read in the other direction. So every tree $T(i)$ is
isomorphic to one with $2\le i\le\lfloor d/2\rfloor+1$. By Lemmas~\ref{lem:equation} and~\ref{lem:compare} we have
$\rho(T(i)^k)\le\rho(T(i+1)^k)$ for $2\le i\le d/2$. Hence $\rho(T(i)^k)\le\rho(B_{n,d}^k)$ for all $i$, and
Lemma~\ref{lem:reduction} gives $\rho(T^k)\le\rho(B_{n,d}^k)$ for every tree $T$ with $n$ vertices and diameter $d$.

Let $d\ge2k-2$. For $2\le i\le d/2$ we have $k\le\frac d2+1\le d+1-i$, so $i\le d+1-k$, and the inequality between $T(i)$
and $T(i+1)$ is strict. So $\rho(T(i)^k)<\rho(B_{n,d}^k)$ if $T(i)$ is not isomorphic to $B_{n,d}$. If $T$ is not
isomorphic to any $T(i)$, then $\rho(T^k)<\rho(B_{n,d}^k)$ by the second part of Lemma~\ref{lem:reduction}. \qed

\subsection{The condition \texorpdfstring{$d\ge2k-2$}{d >= 2k-2}}

Let $3\le d\le2k-3$ and $n\ge d+3$. Then $k\ge3$. In $B_{n,d}^k$ every outer vertex is adjacent to all other vertices,
because on each side of the vertex $v_i$ with $i=\lfloor d/2\rfloor+1$ the path has at most $\lceil d/2\rceil\le k-1$
vertices. Now choose an index $i$ with $2\le i\le d-1$ and $d+2-k\le i\le k-1$. Such an $i$ exists. Let $T$ be the tree
that consists of the path $v_1\cdots v_{d+1}$, of $n-d-2$ vertices joined to $v_i$ and of one vertex joined to $v_{i+1}$. It
has the diameter $d$. All vertices of the path have at most the distance $k-1$ from $v_i$ and from $v_{i+1}$, and the
distance between two outer vertices is $2$ or $3$. So $T^k$ is the same graph as $B_{n,d}^k$. But $T$ has two vertices of
degree at least $3$, and $B_{n,d}$ has only one. So in this case $B_{n,d}$ is not the only tree with the largest value.

\section{All unicyclic graphs}\label{sec:unicyclic}

For $n\ge4$ let $D_n=T_{n,n-2}(2)$. This is a path $v_1v_2\cdots v_{n-1}$ with one more leaf $w$ joined to $v_2$. The leaves
$v_1$ and $w$ have the distance $2$. If we join them by an edge, we get the graph $U_n$, and all other distances stay the
same. So
\begin{equation}\label{eq:DU}
  D_n^k=U_n^k\qquad\text{for all }k\ge2 .
\end{equation}

\begin{lemma}\label{lem:second}
Let $k\ge2$ and $n\ge k+3$, and let $T$ be a tree with $n$ vertices that is not a path. Then $\rho(T^k)\ge\rho(D_n^k)$. If
$k\ge3$, then equality holds only if $T$ is isomorphic to $D_n$.
\end{lemma}

\begin{proof}
We use the moves of Sangeetha C and Das. Let $v$ be a vertex of a tree with two pendant paths $v,x_1,\dots,x_a$ and
$v,y_1,\dots,y_b$, where $a\ge b\ge1$. This means that $x_a$ and $y_b$ are leaves and that all other $x_i$ and $y_i$ have
degree $2$. The move takes the leaf $z=y_b$ away from its neighbor $q_0$, which is $y_{b-1}$ or, for $b=1$, the vertex $v$,
and joins it to $x_a$. By \cite[Lemma 3.1]{SD} no move makes $\rho(T^k)$ larger, and by the proof of
\cite[Proposition 3.4]{SD} there are trees $T=T_0,T_1,\dots,T_s=P_n$, each of which arises from the one before by a move,
such that only the last one is a path.

If we remove from $T_{s-1}$ the vertex that is moved last, a path with $n-1$ vertices is left. So $T_{s-1}$ is one of the
trees $T_{n,n-2}(i)$, and we may assume that $2\le i\le n/2$. By Lemmas~\ref{lem:equation} and~\ref{lem:compare} for $d=n-2$
we have $\rho(T_{s-1}^k)\ge\rho(D_n^k)$. Equality holds only for $i=2$, because the step from $i=2$ to $i=3$ is strict:
$2\le d+1-k$. This proves the first statement, and for the second one we may assume that $T_{s-1}=D_n$. Let $k\ge3$, so
$n\ge6$, and let $T$ be not isomorphic to $D_n$. All moves in $D_n$ lead to $P_n$. So $s\ge2$, and $T''=T_{s-2}$ is not
isomorphic to $D_n$. We show that $\rho(T''^k)>\rho(D_n^k)$.

In the proof of \cite[Lemma 3.1]{SD} for the move from $T''$ to $D_n$, some entries of the positive eigenvector of $D_n^k$
are exchanged on the path between $q_0$ and $x_a$, the other entries stay the same, and the quadratic form of $T''^k$ at the
new vector of length $1$ is at least $\rho(D_n^k)$. It is larger if there is a vertex outside this path whose distance from
$q_0$ is at most $k-1$ and whose distance from $x_a$ is at least $k$, because this vertex is adjacent to $z$ in $T''^k$ and
not in $D_n^k$. The same argument is used in the proof of \cite[Lemma 3.3]{SD}. So we have to find such a vertex.

In $D_n$ the vertex $x_a$ has degree $2$, while $v_1$ and $w$ are joined to a vertex of degree $3$. So $z=v_{n-1}$ and
$x_a=v_{n-2}$. The vertices $x_1,\dots,x_a$ have at most degree $2$ in $D_n$, so $v_2$ is none of them, and $v=v_j$ with
$2\le j=n-2-a\le n-3$.

If $b=1$, then $q_0=v_j$. The distances of the vertices $v_1,\dots,v_{j-1},w$ from $v_j$ are the numbers $1,\dots,j-1$, and
their distances from $x_a$ are larger by $a$. Since $n\ge k+3$, we have $k-a\le j-1$. So one of these vertices has the
distance $\max(1,k-a)$ from $v_j$, and it is as desired.

If $b\ge2$, then $y_1,\dots,y_{b-1}$ is a pendant path at $v_j$ in $D_n$ that does not contain $v_{j+1}$. For $j\ge3$ it would
contain $v_2$, which has degree $3$. So $j=2$, $b=2$, and $q_0=y_1$ is one of the leaves $v_1$ and $w$. The other one of
these two leaves has the distance $2\le k-1$ from $q_0$ and the distance $n-3\ge k$ from $x_a$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor}]
Let $G$ be a unicyclic graph with $n$ vertices that is not isomorphic to $U_n$. We have to show that
$\rho(G^k)>\rho(U_n^k)$. For $k=2$ this follows from Theorem~\ref{thm:cycle}, since only $U_n$ or $C_n$ can have the
smallest value by \cite[Theorem 4.4]{FW}. Let $k\ge3$. For $G=C_n$ we use Theorem~\ref{thm:cycle} again.

If $G$ is not a cycle, then a vertex of its cycle has degree at least $3$. We remove an edge of the cycle that does not
contain this vertex. What remains is a spanning tree $T$ of $G$ that is not a path. Distances in $T$ are not smaller than
distances in $G$, so $T^k$ is a subgraph of $G^k$. With Lemma~\ref{lem:second} and \eqref{eq:DU} we get
\[
  \rho(G^k)\ge\rho(T^k)\ge\rho(D_n^k)=\rho(U_n^k) .
\]
Suppose that both are equalities. Then $T$ is isomorphic to $D_n$, and $G^k=T^k$ by Lemma~\ref{lem:standard}(a). So we may
assume that $G$ arises from $D_n$ if two vertices $x$ and $y$ with a distance $l\ge2$ are joined by an edge. They are not the
leaves $v_1$ and $w$, because $G$ is not isomorphic to $U_n$. So $x$ and $y$ lie on a path $R$ in $D_n$ with $n-1$ vertices.
If $l>k$, then $x$ and $y$ are adjacent in $G^k$ and not in $D_n^k$, a contradiction. If $l\le k$, then $R$ has a part with
$k+1$ edges that contains $x$ and $y$, because $R$ has $n-2\ge k+1$ edges. The ends of this part have the distance $k+1$ in
$D_n$ and at most the distance $k+1-(l-1)\le k$ in $G$, a contradiction.
\end{proof}

By \cite[Theorem 1.1]{SD} the path has the smallest $\rho(T^k)$ among all trees with $n$ vertices. So Lemma~\ref{lem:second}
says that $D_n$ has the second smallest value if $n\ge k+3$.

\section{Open questions}\label{sec:open}

Theorem~\ref{thm:trees} answers only one part of Question 5.3 in \cite{SD}. Which trees with $n$ vertices and diameter $d$
have the smallest $\rho(T^k)$? The questions for given maximum degree, for given matching number and for the distance matrix
are also open, as far as we know.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages and share no code.
Each of them runs for less than a minute. The proofs do not use them.

The program \file{verify.py} starts from the definitions and compares spectral radii with fractions, without rounding
errors. It checks the numbers in the proof of Theorem~\ref{thm:cycle} for $2\le k\le8$ and $n\le60$. For $2\le k\le5$ it
checks Corollary~\ref{cor} for all unicyclic graphs with at most $9$ vertices, and Theorem~\ref{thm:trees} and
Lemma~\ref{lem:second} for all trees with at most $11$ vertices.

The program \file{second\_check.py} follows the proofs. It checks every step of the proof of Lemma~\ref{lem:compare} with
fractions for $4\le d\le13$ and $2\le k\le5$. In floating point arithmetic it checks Lemmas~\ref{lem:reduction}
and~\ref{lem:equation} for trees with up to $12$ vertices, and all moves in trees with up to $9$ vertices.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}